\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{float}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\Dio}{\operatorname{Dio}}

\begin{document}

\hypersetup{pdftitle={Rational approximations with periodic denominators to the prime constant and related
numbers},pdfauthor={Shawn Krisman}}
\title[Periodic denominators and the prime constant]{Rational approximations with periodic denominators to the
prime constant and related numbers}

\author{Shawn Krisman}


\begin{abstract}
Let $b\ge2$ be an integer and let $\rho_b=\sum_p b^{-p}$, the sum over all primes. We prove that for every $\eta>0$
there are only finitely many rational numbers $a/(b^s(b^t-1))$ with $s\ge0$, $t\ge1$ and
$|\rho_b-a/(b^s(b^t-1))|<(b^s(b^t-1))^{-1-\eta}$. In the notation of Amou and Bugeaud this says $v_b'(\rho_b)=0$;
equivalently, the characteristic word of the primes has Diophantine exponent~$1$ in the sense of Adamczewski and
Bugeaud. The same holds for $\sum_{n\ge1}b^{-n^2}$. The proof reads approximations of this shape off long periodic
windows of the digit sequence, shows that such a window has length proportional to its position, and rules out a
long periodic window in the primes with the Siegel--Walfisz theorem applied to the least prime not dividing the
period. For the squares a divisor bound replaces the primes in progressions.

More generally, for a set $A$ of positive integers let $\xi_A=\sum_{n\in A}b^{-n}$. We show that $\xi_A$ is
irrational with $v_b'(\xi_A)=0$ if and only if $A$ has no periodic window whose length is proportional both to its
position and to its period, a combinatorial condition that does not depend on $b$ and is equivalent to the characteristic word of $A$ having
Diophantine exponent~$1$. For $b\ge3$ this is a reformulation of known facts; in base $2$ we need a new carry lemma.
As corollaries, $v_b'(\xi_A)=0$ for every $b\ge2$ when $A$ is the set of integer parts $\lfloor n^c\rfloor$ for a
real $c>1$, the $k$-free numbers, the sums of two squares, the primes in an arithmetic progression, or a
$\mathcal B$-free set satisfying a growth condition.
\end{abstract}

\maketitle

\section{Introduction}

For an integer $b\ge2$ the \emph{prime constant} in base $b$ is
\[
\rho_b=\sum_{p\text{ prime}}b^{-p}=\sum_{n\ge1}\varepsilon_n b^{-n},\qquad \varepsilon_n=\begin{cases}1,&n\text{ prime},\\
0,&\text{otherwise}.\end{cases}
\]
Its base-$b$ digits are the values of the prime indicator, so a rational approximation read off the expansion
reflects a pattern in the primes. Truncating the expansion at a digit $s$ gives approximations $a/b^s$. Truncating
and then repeating a block of $t$ digits gives approximations with denominator
\begin{equation}\label{eq:q}
q=q(s,t)=b^s(b^t-1),\qquad s\ge0,\ t\ge1.
\end{equation}
Every rational number has such a denominator, since its base-$b$ expansion is eventually periodic
\cite[Ch.~IX]{HW08}. Note that $b^{s+t-1}\le q<b^{s+t}$.

\begin{definition}\label{def:V}
For a real number $\xi$ let $V_b(\xi)$ be the supremum of the real numbers $v$ for which there are infinitely many
triples $(a,s,t)\in\ZZ\times\ZZ_{\ge0}\times\ZZ_{\ge1}$ with $|\xi-a/q(s,t)|<q(s,t)^{-v}$.
\end{definition}

Taking $a$ nearest to $q\xi$ shows $V_b(\xi)\ge1$. Amou and Bugeaud \cite[Definition~1]{AB10} define, for irrational $\xi$,
$v_b'(\xi)$ as the supremum of the $v$ for which $\nrm{b^r(b^s-1)\xi}<(b^{r+s})^{-v}$ has infinitely many solutions in positive
integers $r,s$; here $\nrm{\cdot}$ is the distance to the nearest integer. Since $q(s,t)$ and $b^{s+t}$ differ by a
factor at most $b$, and replacing $s=0$ by $s=1$ changes $q$ by the factor $b$, one has $V_b(\xi)=1+v_b'(\xi)$ for
irrational $\xi$. They also define $v_b(\xi)$ through $\nrm{b^n\xi}<(b^n)^{-v}$, and $v_b'\ge v_b\ge0$.

For $\rho_b$, the bound $v_b(\rho_b)=0$ follows at once from $p_{n+1}-p_n=o(p_n)$: approximations of the shape $a/b^s$
come from runs of zero digits, that is, from prime gaps. The exponent $v_b'$ also sees periodic patterns. A good
approximation $a/q(s,t)$ forces the prime indicator to be $t$-periodic on a long window after position $s$
(Lemma~\ref{lem:A}). Our main result is that the primes admit no periodic window of length proportional to $s+t$.

\begin{theorem}\label{thm:main}
Let $b\ge2$ and $\eta>0$. There are only finitely many triples $(a,s,t)$ with $s\ge0$, $t\ge1$ and
\[
\Bigl|\rho_b-\frac{a}{b^s(b^t-1)}\Bigr|<\bigl(b^s(b^t-1)\bigr)^{-1-\eta}.
\]
Equivalently, $V_b(\rho_b)=1$, that is, $v_b'(\rho_b)=0$.
\end{theorem}

\begin{theorem}\label{thm:squares}
Let $b\ge2$ and $\sigma_b=\sum_{n\ge1}b^{-n^2}$. Then $V_b(\sigma_b)=1$, that is, $v_b'(\sigma_b)=0$.
\end{theorem}

No condition relates $s$ and $t$. The ordinary irrationality exponent of $\rho_b$ is a different matter;
Theorem~\ref{thm:main} says nothing about it.
Theorem~\ref{thm:main} concerns only denominators of the shape~\eqref{eq:q}, for which the question becomes one about
the primes. Theorem~\ref{thm:main} also re-proves the classical irrationality of $\rho_b$: a rational number has
$V_b=\infty$.

The link between $v_b'$ and periodic patterns in the expansion is standard. Amou and Bugeaud
\cite[\S1, including the remark after Definition~1]{AB10} note that $v_b'$ is closely related to the Diophantine exponent
$\Dio$ of an infinite word introduced by Adamczewski and Bugeaud \cite{AB07}; see also \cite[Ch.~7 and
App.~A]{Bug12}. For digit sequences with values in $\{0,1\}$ we state the exact relation as
Proposition~\ref{prop:principle}. We include a short proof (Lemma~\ref{lem:A}), because base $2$ needs a carry
argument, and we claim no novelty for it. In this language Theorem~\ref{thm:main} says that the characteristic word
of the primes has Diophantine exponent~$1$ (Remark~\ref{rem:Dio}). Words with Diophantine exponent~$1$ are generic
in the sense of measure \cite[Theorem~1.2 and the remark after it]{Ngu26} (Nguyen's exponent agrees with that of
\cite{AB07}; see Remark~\ref{rem:Nguyen}); among explicit words, Nguyen
\cite[\S5]{Ngu26} treats the Champernowne word. We have not found Theorem~\ref{thm:main} or
Theorem~\ref{thm:squares} in the literature, nor the corollaries of Section~\ref{sec:other}.

The proof of Theorem~\ref{thm:main} has three steps.
\begin{enumerate}
\item A good approximation with denominator $q(s,t)$ forces $\varepsilon_{n+t}=\varepsilon_n$ for all $n$ in a
window $(s,s+L]$ with $L\ge\eta(s+t)-5$ (Lemma~\ref{lem:A}).
\item Such a window has length at least a fixed proportion of its right end $X=s+L$, and $t\le(X+5)/\eta$, uniformly
in the shape of $(s,t)$ (Lemma~\ref{lem:window}).
\item Let $\ell$ be the least prime not dividing $t$, so $\ell\ll\log X$. By the Siegel--Walfisz theorem the window
contains a prime $p\equiv-t\pmod\ell$. Then $p+t$ is a multiple of $\ell$ larger than $\ell$, although periodicity
says $p+t$ is prime.
\end{enumerate}
Step~3 makes the threshold beyond which no approximation exists ineffective; Remark~\ref{rem:effective} explains two
ways to make it effective. Section~\ref{sec:controls} checks the argument against digit sets where the conclusion
fails, and reports the longest periodic windows among the first $10^5$ binary digits of $\rho_2$.

Section~\ref{sec:other} isolates what the proof uses. For any $A\subseteq\ZZ_{\ge1}$ and $b\ge2$,
Theorem~\ref{thm:G} shows that $\xi_A=\sum_{n\in A}b^{-n}$ is irrational with $v_b'(\xi_A)=0$ if and only if $A$
has property~P (Definition~\ref{def:P}): no periodic window whose length is proportional both to its position and to
its period. Equivalently,
the characteristic word of $A$ has Diophantine exponent~$1$ in the sense of \cite{AB07}. For $b\ge3$ this is a
reformulation of Proposition~\ref{prop:principle}; the new ingredient is a carry lemma for base~$2$
(Lemma~\ref{lem:A2}) that needs no hypothesis on~$A$. Two mechanisms verify property~P: a local (congruence)
obstruction, as for the primes, and rigid gaps, as for the squares. They give $v_b'(\xi_A)=0$ for the integer parts
$\lfloor n^c\rfloor$ with $c>1$ real (Corollary~\ref{cor:pc}, which also gives a second proof of
Theorem~\ref{thm:squares}), the $k$-free numbers (Corollary~\ref{cor:kfree}), $\mathcal B$-free sets under a
growth condition (Corollary~\ref{cor:Bfree}), the sums of two squares (Corollary~\ref{cor:s2sq}) and the primes in
an arithmetic progression (Corollary~\ref{cor:pap}). Beatty sequences and eventually periodic sets serve as
controls.

\section{Periodic windows and the exponent $V_b$}\label{sec:principle}

Let $A\subseteq\ZZ_{\ge1}$, let $\varepsilon_n=\varepsilon_n(A)$ be its indicator, and put
$\xi_A=\sum_{n\in A}b^{-n}$. For $s\ge0$ and $t\ge1$ let
\begin{gather*}
\delta_n=\delta_n(t)=\varepsilon_{n+t}-\varepsilon_n\in\{-1,0,1\},\\
L_A(s,t)=\sup\{L\ge0:\ \delta_n=0\text{ for }s<n\le s+L\}.
\end{gather*}
So $L_A(s,t)$ is the length of the longest window starting after position $s$ on which the indicator is
$t$-periodic. If $\varepsilon$ is not eventually periodic, then $L_A(s,t)<\infty$ for all $s,t$.

\begin{lemma}[digits and windows]\label{lem:A}
If $b=2$, assume that $A$ contains no three consecutive integers. Let $s\ge0$ and $t\ge1$ be such that
$L=L_A(s,t)$ is finite, and let $q=q(s,t)$. Then
\[
b^{-L-4}\le\nrm{q\xi_A}\le\frac{b^{-L}}{b-1}.
\]
More precisely, the lower bound is $\frac{b-2}{b-1}b^{-L-1}$ for $b\ge3$.
\end{lemma}

\begin{proof}
We have
\[
q\xi_A=\sum_{n\ge1}\varepsilon_nb^{s+t-n}-\sum_{n\ge1}\varepsilon_nb^{s-n}
=\sum_{m=1-t}^{0}\varepsilon_{m+t}b^{s-m}+\sum_{m\ge1}\delta_mb^{s-m}.
\]
The terms with $m\le s$ are integers, so $q\xi_A\equiv F\pmod 1$ with $F=\sum_{j\ge1}\delta_{s+j}b^{-j}$. By the
definition of $L$, $\delta_{s+j}=0$ for $j\le L$, and $k=L+1$ is the first index with $\delta_{s+k}\ne0$. The upper
bound follows from $\nrm{q\xi_A}\le|F|\le\sum_{j>L}b^{-j}=b^{-L}/(b-1)$.

Let $b\ge3$. Then $|F|\le1/(b-1)\le1/2$, so $\nrm{q\xi_A}=|F|$, and
$|F|\ge b^{-k}-\sum_{j>k}b^{-j}=\frac{b-2}{b-1}b^{-k}\ge b^{-L-2}$.

Let $b=2$. We may assume $\delta_{s+k}=+1$: if $\delta_{s+k}=-1$, replace $F$ by $-F$, which exchanges the roles
of $\varepsilon_n$ and $\varepsilon_{n+t}$, and the argument below applies verbatim. Let $J>k$ be the least index
with $\delta_{s+J}\ne-1$. For $k<j<J$ we have $\delta_{s+j}=-1$, hence $\varepsilon_{s+j}=1$. These are $J-k-1$
consecutive elements of $A$, so $J\le k+3=L+4$. Next,
\[
F=2^{-k}-\sum_{k<j<J}2^{-j}+\delta_{s+J}2^{-J}+\sum_{j>J}\delta_{s+j}2^{-j}
\ge2^{-(J-1)}+0-2^{-J}=2^{-J},
\]
because $\delta_{s+J}\in\{0,1\}$. If $k\ge2$ then $F\le\sum_{j\ge k}2^{-j}\le1/2$, so
$\nrm{q\xi_A}=F\ge2^{-J}\ge2^{-L-4}$. If $k=1$, let $J'$ be the least index with $\delta_{s+J'}\ne1$. For $j<J'$ we
have $\varepsilon_{s+t+j}=1$, again consecutive elements of $A$, so $J'\le3$. Then
$1-F=\sum_{j\ge1}(1-\delta_{s+j})2^{-j}\ge2^{-J'}\ge1/8$, and
$\nrm{q\xi_A}=\min(F,1-F)\ge2^{-4}=2^{-L-4}$.
\end{proof}

For $A$ the set of primes the hypothesis for $b=2$ holds because among three consecutive integers one is even and
larger than $2$, unless the three are $1,2,3$ or $2,3,4$. The indicator of the primes is not eventually periodic: if
$\varepsilon_{n+t}=\varepsilon_n$ for all $n>s$, take a prime $p>s$; then $p(1+t)=p+pt$ would be prime. For the
squares, no two elements of $A$ are consecutive. An exact check of Lemma~\ref{lem:A} for $\rho_2$ ($s,t<120$) and
$\rho_3$ ($s,t<80$) gives $\bigl|{-\log_b\nrm{q\rho_b}}-L\bigr|\le4.0$ and $\le1.96$ respectively
(\texttt{anc/lemmaA\_check.py}).

\begin{proposition}[the window principle]\label{prop:principle}
Let $\varepsilon(A)$ be not eventually periodic, and if $b=2$ let $A$ contain no three consecutive integers. Then
\[
V_b(\xi_A)=1+\limsup_{s+t\to\infty}\frac{L_A(s,t)}{s+t}.
\]
\end{proposition}

\begin{proof}
Let $\lambda$ be the $\limsup$. If $0<\lambda'<\lambda$, there are infinitely many pairs $(s,t)$ with
$L_A(s,t)\ge\lambda'(s+t)$. For them Lemma~\ref{lem:A} and $q<b^{s+t}$ give $\nrm{q\xi_A}\le b^{-\lambda'(s+t)}<
q^{-\lambda'}$, so the integer $a$ nearest to $q\xi_A$ satisfies $|\xi_A-a/q|<q^{-1-\lambda'}$. Hence
$V_b(\xi_A)\ge1+\lambda$.

Conversely let $v>1$, and suppose that infinitely many triples satisfy $|\xi_A-a/q|<q^{-v}$, that is,
$|q\xi_A-a|<q^{1-v}<1$. Each pair $(s,t)$ allows at most two values of $a$. So infinitely many pairs occur, and
$s+t\to\infty$ along them. Lemma~\ref{lem:A} and $q\ge b^{s+t-1}$ give $b^{-L-4}<b^{-(v-1)(s+t-1)}$, that is,
$L_A(s,t)/(s+t)>v-1-(v+3)/(s+t)$. Hence $\lambda\ge v-1$.
\end{proof}

\begin{remark}\label{rem:Dio}
Let $\varepsilon=\varepsilon_1\varepsilon_2\cdots$ be viewed as an infinite word. A prefix of the form $UV^w$ with
$|U|=s$, $|V|=t$ and $|V^w|=t+L$ is exactly a $t$-periodic window $(s,s+L]$, and
$|UV^w|/|UV|=1+L/(s+t)$. Comparing with the definition of $\Dio$ in \cite[\S2]{AB07}, Proposition~\ref{prop:principle}
gives $\Dio(\varepsilon)=V_b(\xi_A)$ under the hypotheses of Proposition~\ref{prop:principle}: $\varepsilon$ is not
eventually periodic and, for $b=2$, $A$ contains no three consecutive integers. If $\lambda=0$, both sides equal $1$.
If $\lambda>0$ and $0<\lambda'<\lambda$, condition (iii) there, that $|V_n^{w_n}|$ increases, holds along a
subsequence, because $t+L\to\infty$ whenever $s+t\to\infty$ with $L\ge\lambda'(s+t)$. In the other direction,
prefixes $U_nV_n^{w_n}$ with ratio at least $\rho>1$ and $|V_n^{w_n}|\to\infty$ must have $s+t\to\infty$, since a
fixed pair $(s,t)$ has a finite window. In particular Theorems~\ref{thm:main} and \ref{thm:squares} say that the characteristic
words of the primes and of the squares have Diophantine exponent $1$.
\end{remark}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{lemma}[proportional windows]\label{lem:window}
Let $A$ be as in Proposition~\ref{prop:principle}, let $0<\eta\le1$, and let $s\ge0$, $t\ge1$ satisfy
$\nrm{q(s,t)\xi_A}<q(s,t)^{-\eta}$. Put $L=L_A(s,t)$ and $X=s+L$. Then
\begin{equation}\label{eq:window}
L\ge\eta(s+t)-5,\qquad L\ge\frac{\eta X-5}{2},\qquad t\le\frac{X+5}{\eta}.
\end{equation}
In particular, if $X\ge15/\eta$, then the interval $J=\bigl((1-\eta/3)X,\,X\bigr]$ is contained in $(s,s+L]$, and
$\varepsilon_{n+t}=\varepsilon_n$ for every $n\in J$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:A} and $q\ge b^{s+t-1}$, $b^{-L-4}\le\nrm{q\xi_A}<b^{-\eta(s+t-1)}$, so
$L>\eta(s+t)-\eta-4\ge\eta(s+t)-5$. Then $\eta X=\eta s+\eta L\le\eta(s+t)+L\le2L+5$, which is the second bound, and
$\eta t\le\eta(s+t)\le L+5\le X+5$, which is the third. If $X\ge15/\eta$, then
$L\ge(\eta X-5)/2\ge\eta X/3$, so $X-L\le(1-\eta/3)X$.
\end{proof}

The bounds~\eqref{eq:window} are uniform in the shape of $(s,t)$. If $s\gg t$, the window is longer than $\eta s-5$.
If $t\gg s$, it is longer than $\eta t-5$ and may be much shorter than $t$; then the window $(s,s+L]$ and its
translate $(s+t,s+t+L]$ are disjoint. This does not matter below. We only use that every prime $p$ in the window has
$p+t$ prime.

\begin{lemma}\label{lem:ell}
For $t\ge1$ let $\ell(t)$ be the least prime not dividing $t$. Then $\ell(t)\le C(1+\log t)$ for an absolute
constant $C$.
\end{lemma}

\begin{proof}
Every prime below $\ell=\ell(t)$ divides $t$, so $\theta(\ell-1)=\sum_{p<\ell}\log p\le\log t$. By Chebyshev's
bound $\theta(x)\ge cx$ for $x\ge2$ \cite[Ch.~XXII]{HW08}, $\ell\le 2+c^{-1}\log t$.
\end{proof}

We use the Siegel--Walfisz theorem in the following form \cite[Ch.~22]{Dav00}, \cite[Ch.~11]{MV07}. For every
$B>0$ there is $c_B>0$ such that, uniformly for $1\le k\le(\log x)^B$ and $\gcd(a,k)=1$,
\begin{equation}\label{eq:SW}
\psi(x;k,a)=\sum_{\substack{n\le x\\ n\equiv a\ (\mathrm{mod}\ k)}}\Lambda(n)=\frac{x}{\varphi(k)}
+O_B\bigl(x\exp(-c_B\sqrt{\log x})\bigr).
\end{equation}
The constants $c_B$ and the implied constant are not effectively computable.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
A triple for $\eta>1$ is also a triple for $\eta=1$, so let $0<\eta\le1$. For a triple $(a,s,t)$ as in the theorem,
$|q\rho_b-a|<q^{-\eta}$, so $\nrm{q\rho_b}<q^{-\eta}$, and each pair $(s,t)$ carries at most two values of $a$. It
therefore suffices to show that $s+t$ is bounded over the pairs $(s,t)$ with $\nrm{q(s,t)\rho_b}<q(s,t)^{-\eta}$.

Fix such a pair. Let $L$, $X$ and $J$ be as in Lemma~\ref{lem:window}, applied to $A$ the set of primes, and let
$\ell=\ell(t)$. By Lemma~\ref{lem:ell} and \eqref{eq:window},
\[
\ell\le C\bigl(1+\log((X+5)/\eta)\bigr)\le(\log X)^2
\]
once $X\ge X_1(\eta)$. Assume $X\ge\max(X_1(\eta),15/\eta)$, so that $J\subseteq(s,s+L]$. Put $Y=(1-\eta/3)X$, so
that also $\ell\le(\log X)^2\le(\log Y)^3$ for large $X$. Apply~\eqref{eq:SW} with $B=3$, $k=\ell$ and
$a\equiv-t\pmod\ell$, at $x=X$ and at $x=Y$; here $\gcd(a,\ell)=1$ because $\ell\nmid t$. Subtracting gives
\[
\begin{split}
\sum_{\substack{Y<n\le X\\ n\equiv-t\ (\mathrm{mod}\ \ell)}}\Lambda(n)&=\frac{X-Y}{\ell-1}+O\bigl(X\exp(-c_3\sqrt{\log Y})\bigr)\\
&\ge\frac{\eta X}{3(\log X)^2}+O\bigl(X\exp(-c_3\sqrt{\log Y})\bigr).
\end{split}
\]
The prime powers $p^j\le X$ with $j\ge2$ contribute at most $2\sqrt X\,(\log X)^2$ to the left side, since there are at
most $\sqrt X\log_2X$ of them and each contributes $\log p\le\log X$. Hence there is
$X_0(\eta)\ge\max(X_1(\eta),15/\eta)$ such that, for $X\ge X_0(\eta)$, the interval $J$ contains a prime
$p\equiv-t\pmod\ell$ and $Y>(\log X)^2$.

For this prime, $p\in(s,s+L]$ and $\varepsilon_p=1$, so $\delta_p=0$ gives $\varepsilon_{p+t}=1$: the number $p+t$
is prime. But $\ell\mid p+t$, and $p+t>p>Y>(\log X)^2\ge\ell$. This is a contradiction. Hence $X<X_0(\eta)$ for
every such pair, and $s+t\le(L+5)/\eta\le(X_0(\eta)+5)/\eta$ by~\eqref{eq:window}. So $s+t$ is bounded, and the
first assertion follows. The equivalence with $V_b(\rho_b)=1$ and $v_b'(\rho_b)=0$ is Definition~\ref{def:V} and the
discussion after it.
\end{proof}

For odd $t$ we have $\ell=2$ and the argument is parity; $\ell$ grows only when $t$ is divisible by all small primes.

\begin{remark}[effectivity]\label{rem:effective}
The only ineffective input is the Siegel--Walfisz theorem, and the moduli used are primes $\ell\ll\log X$. Two
routes give an effective $X_0(\eta)$.
\begin{enumerate}
\item \emph{Page-type bound (sketch).} For $k\le\exp(c\sqrt{\log x})$ one has effectively
$\psi(x;k,a)=x/\varphi(k)-\chi_1(a)x^{\beta_1}/(\varphi(k)\beta_1)+O(x\exp(-c\sqrt{\log x}))$, where the middle term
is present only if some real character $\chi_1$ modulo $k$ has an exceptional zero $\beta_1$ \cite[Ch.~20]{Dav00},
and $1-\beta_1\gg k^{-1/2}(\log k)^{-2}$ effectively \cite[Ch.~14]{Dav00}. Over $(Y,X]$ the middle term is at most
$Y^{\beta_1-1}(X-Y)/\varphi(k)$ in absolute value. For $k=\ell\ll\log X$ the factor $Y^{\beta_1-1}$ is at most
$\exp(-c'\sqrt{\log X}/(\log\log X)^2)$, so the argument above goes through with effective constants.
\item \emph{Upper-bound sieve.} One may replace Step~3 by counting: by the prime number theorem the window contains
$\gg\eta X/\log X$ primes, while by Brun's or Selberg's sieve \cite{HR74} the number of $n$ in an interval of length
$L$ with $n$ and $n+t$ both prime is $\ll(t/\varphi(t))^2L/(\log L)^2+\sqrt L$, uniformly in $t$ and in the position of
the interval. Since $t/\varphi(t)\ll\log\log t$ and $\log L\ge\log X-O_\eta(1)$, the two bounds are incompatible for
large $X$. This was our first proof. We have not audited the constants of the sieve bound in the uniform interval
form needed, so we state this route only as a sketch.
\end{enumerate}
\end{remark}

\begin{remark}[quantitative forms]\label{rem:quant}
(a) Theorem~\ref{thm:main} cannot be sharpened to $|\rho_b-a/q|\ge q^{-1-\eta(q)}$ for all large $q$ of the
form~\eqref{eq:q} with $\eta(q)=o(\log\log q/\log q)$. Indeed, consecutive primes
$p<p'$ with $p'-p\ge\tfrac12\log p$ occur infinitely often, since otherwise $\sum_{p_n\le x}(p_{n+1}-p_n)\le
\tfrac12\theta(x)+O(1)$ would contradict $\theta(x)\sim x$. For such $p$ take $s=p$, $t=1$ and
$a/q=\sum_{p''\le p}b^{-p''}$, written with denominator $q=b^p(b-1)$. Then $|\rho_b-a/q|\le2b^{-p'}$ and $q<b^{p+1}$,
so $|\rho_b-a/q|<q^{-1-\eta(q)}$ with $\eta(q)\gg\log\log q/\log q$. Known results on large prime gaps improve
this by iterated-logarithm factors. Rankin \cite{Ran38} showed that $p'-p\ge c\log p\,\log_2p\,\log_4p/(\log_3p)^2$
infinitely often, where $\log_k$ is the $k$-fold iterated logarithm, and Ford, Green, Konyagin, Maynard and Tao
\cite{FGKMT18} removed one factor $\log_3p$ from the denominator. Since $p\asymp\log q$, the same construction gives
$\eta(q)\gg\log_2q\,\log_3q\,\log_5q/(\log q\,\log_4q)$ infinitely often.

(b) \emph{(Sketch.)} In the other direction, for every $\epsilon>0$ and all large $q$ of the form~\eqref{eq:q},
\[
|\rho_b-a/q|\ge q^{-1-(\log q)^{-5/12+\epsilon}}.
\]
With $\eta=(\log q)^{-5/12+\epsilon}$, Lemma~\ref{lem:window} gives a window of length $L\ge\eta(s+t)-5$, and a short
case distinction ($L\ge s$ or $L<s$) shows $L\ge X^{7/12+\epsilon/2}$ for large $q$. Huxley's theorem \cite{Hux72}
then gives $\gg L/\log X$ primes in the window, and the uniform sieve bound of
Remark~\ref{rem:effective}(2) gives the contradiction as before. This depends on the same unaudited sieve input, so we
do not claim it as proved.
\end{remark}

\section{Proof of Theorem~\ref{thm:squares}}\label{sec:squares}

\begin{proof}[Proof of Theorem~\ref{thm:squares}]
Let $A=\{n^2:n\ge1\}$. No two elements of $A$ are consecutive, and $\varepsilon(A)$ is not eventually periodic (it
has density $0$ and infinitely many ones), so Lemmas~\ref{lem:A} and \ref{lem:window} apply. By
Proposition~\ref{prop:principle} it suffices to show that, for fixed $0<\eta\le1$, $s+t$ is bounded over the pairs
with $\nrm{q\sigma_b}<q^{-\eta}$.

Fix such a pair, with $L$, $X$, $J$ as in Lemma~\ref{lem:window}, and assume $X\ge15/\eta$. If $m^2\in J$, then
$\varepsilon_{m^2}=1$, so $\varepsilon_{m^2+t}=1$ and $m^2+t=k^2$ for some integer $k>m$. Then $d=k-m$ is a divisor
of $t$ with $k+m=t/d$, and $d$ determines $m=(t/d-d)/2$. So at most $\tau(t)$ squares lie in $J$, where $\tau$ is
the number of divisors.

On the other hand, using $1-\sqrt{1-x}\ge x/2$ for $0\le x\le1$, the number of squares in $J$ is at least
\[
\sqrt X-\sqrt{(1-\eta/3)X}-1\ge\frac{\eta}{6}\sqrt X-1.
\]
By the divisor bound $\tau(t)\ll_\delta t^\delta$ \cite[\S18.1]{HW08} with $\delta=1/4$ and by \eqref{eq:window},
$\tau(t)\ll((X+5)/\eta)^{1/4}$. Thus $\frac{\eta}{6}\sqrt X-1\ll\eta^{-1/4}(X+5)^{1/4}$, which bounds $X$ in terms of
$\eta$. Then $s+t\le(X+5)/\eta$ is bounded as well.
\end{proof}

Remark~\ref{rem:squares2} gives a second proof, without the divisor bound.

\section{Controls and numerics}\label{sec:controls}

Each step of the proof uses a property of the digit set. The following sets, for which the conclusion is false, show
where each property enters.

\begin{remark}[controls]\label{rem:controls}
\begin{enumerate}
\item \emph{The congruence step.} Let $A=\{n\ge1:\gcd(n,6)=1\}$. Then
$\xi_A=(b^5+b)/(b^6-1)$ is rational and $V_b(\xi_A)=\infty$. Lemma~\ref{lem:A} applies to every pair with a finite
window, since $A$ has no two consecutive elements. For $t=6$ the window is infinite, so the conclusion of
Lemma~\ref{lem:window} holds trivially, and $A$ has density $1/3$ in every long interval. The proof fails at the last step. For $t=6$ we get $\ell=5$, and $A$ does contain elements
$n\equiv-6\pmod5$ in the window, but $n+6\in A$ although $5\mid n+6$. The property of the primes used there, that no
element of $A$ larger than $\ell$ is divisible by $\ell$, holds for $A$ only when $\ell\in\{2,3\}$. Accordingly, the
argument does exclude every period $t$ with $6\nmid t$: for those $\ell\le3$ and the windows have bounded length.
\item \emph{The density step.} Let $A=\{2^k:k\ge0\}$ or $A=\{k!:k\ge1\}$. Lemmas~\ref{lem:A} and \ref{lem:window} apply, but
the windows contain no elements of $A$, so periodicity is vacuous. For $A=\{2^k\}$, $s=2^k$ and $t=1$ the window
$(2^k,2^{k+1}-2]$ has length $2^k-2$. So $V_b\ge2$ by Proposition~\ref{prop:principle}; in fact
$|\xi_A-a/q|\asymp q^{-2}$ for the truncations. For $A=\{k!\}$ the windows $(k!,(k+1)!-2]$ give $V_b=\infty$. In the
proof for primes the corresponding input is the prime number theorem in progressions; for the squares it is the
count of squares in $J$.
\end{enumerate}
We checked both controls with exact integer arithmetic. For $A=\{n:\gcd(n,6)=1\}$ and $t=6$ the window runs to the
end of the computed range; for $A=\{2^k\}$ at $s=2^k$, $t=1$ ($5\le k\le10$) the measured $-\log_2\nrm{q\xi_A}$ equals
$s$ up to $O(2^{-2s})$, that is, $L+2$; for $A=\{k!\}$ at $s=24,120$ it equals $L+2$ to three decimals
(\texttt{anc/controls\_check.py}).
\end{remark}

Table~\ref{tab:windows} lists, for several thresholds $T$, the pair $(s,t)$ with $s+t\ge T$ that maximises
$L_A(s,t)/(s+t)$ for $A$ the primes, among periods $t<N/2$ and windows that end inside the first $N$ digits
($N=10^4$ for the first six rows and $N=10^5$ for the last two). The value $1+L/(s+t)$ approximates the exponent of
the best approximation with denominator $q(s,t)$, by Lemma~\ref{lem:A}. The computation is an exact sieve
(\texttt{anc/windows.py}; output in \texttt{anc/windows\_N10000.json} and \texttt{anc/windows\_N100000.json}).

\begin{table}[H]
\centering
\caption{Longest relative periodic windows of the prime indicator.}\label{tab:windows}
\begin{tabular}{rrrrr}
\toprule
$T$ & $s$ & $t$ & $L$ & $1+L/(s+t)$\\
\midrule
$10$ & $4$ & $6$ & $14$ & $2.400$\\
$30$ & $19$ & $30$ & $27$ & $1.551$\\
$100$ & $10$ & $90$ & $18$ & $1.180$\\
$300$ & $67$ & $360$ & $41$ & $1.096$\\
$1000$ & $118$ & $882$ & $44$ & $1.044$\\
$3000$ & $1921$ & $1440$ & $45$ & $1.013$\\
$10^4$ & $8177$ & $2940$ & $65$ & $1.0059$\\
$3\cdot10^4$ & $12319$ & $24150$ & $129$ & $1.0035$\\
\bottomrule
\end{tabular}
\end{table}

The best periods $6,30,90,360,882,1440,2940,24150$ are all divisible by $6$, and six of the eight by $30$, as the
proof suggests: such periods push the modulus $\ell$ up. The maximal windows grow slowly. In a random model where
$n$ is prime with probability $1/\log n$, corrected by the Hardy--Littlewood singular series for the pair $(n,n+t)$,
a given window of length $L$ near $X$ is $t$-periodic with probability about $\exp(-2L/\log X)$. Since there are
$X^{O(1)}$ pairs $(s,t)$ to try, the longest windows have length $\asymp(\log X)^2$, and periods with a large singular
series are favoured. This heuristic suggests $|\rho_b-a/q|\ge q^{-1-O((\log\log q)^2/\log q)}$. That is what the construction of
Remark~\ref{rem:quant}(a) would give if prime gaps of size $(\log p)^2$ occur, as Cram\'er's model predicts. It lies
above the proved infinitely-often bounds there and is much stronger than Remark~\ref{rem:quant}(b). We have not tried to prove it.

\section{Other digit sets}\label{sec:other}

In this section $A\subseteq\ZZ_{\ge1}$ is arbitrary, $\varepsilon=\varepsilon(A)$, $\delta_n=\delta_n(t)$ and
$L_A(s,t)$ are as in Section~\ref{sec:principle}, intervals $(x,y]$ denote sets of integers, and
\[
\lambda_A=\limsup_{s+t\to\infty}\frac{L_A(s,t)}{s+t}\in[0,\infty].
\]
If $\varepsilon$ is eventually periodic, then $L_A(s,t)=\infty$ for some $t$ and all large $s$, so $\lambda_A=\infty$;
moreover $\xi_A$ is rational and $V_b(\xi_A)=\infty$, since $\xi_A=a/q(s_0,t_0)$ implies
$\xi_A=ab^m/q(s_0+m,t_0)$ for every $m\ge0$. Conversely, if $\xi_A$ is rational, then $\varepsilon$ is eventually
periodic: for $b\ge3$ the $\varepsilon_n$ are the base-$b$ digits of $\xi_A$, and for $b=2$ both binary expansions of
a rational number are eventually periodic \cite[Ch.~IX]{HW08}.

\subsection{Property P and the equivalence theorem}

\begin{definition}[property P]\label{def:P}
For $X>0$ and $0<\theta<1$ let $J_X=J_X(\theta)=((1-\theta)X,X]$. The set $A$ has \emph{property~P} if for every
$\theta\in(0,1)$ and every $K\ge1$ there is $X_0=X_0(\theta,K)$ such that for every real $X\ge X_0$ and every integer
$t$ with $1\le t\le KX$ some $n\in J_X$ has $\varepsilon_n\ne\varepsilon_{n+t}$.
\end{definition}

Thus P fails for $(\theta,K)$ exactly when there are arbitrarily large $X$ and periods $t\le KX$ such that
$\varepsilon$ is $t$-periodic on $J_X$: a periodic window whose length is proportional to its right end, with a period
at most proportional to it.

\begin{lemma}\label{lem:Pcomb}
Let $A\subseteq\ZZ_{\ge1}$.
\begin{enumerate}
\item If property P fails for $(\theta,K)$, then $\lambda_A\ge\theta/(1-\theta+K)\ge\theta/(1+K)$.
\item If $\lambda_A>\lambda'>0$, then property P fails for $\theta=\lambda'/(1+\lambda')$ and $K=\max(1,1/\lambda')$.
\item $\Dio(\varepsilon)=1+\lambda_A$, where $\Dio$ is the Diophantine exponent of \cite[\S2]{AB07}.
\end{enumerate}
In particular, $A$ has property P $\iff$ $\lambda_A=0$ $\iff$ $\Dio(\varepsilon)=1$.
\end{lemma}

\begin{proof}
(1) There are arbitrarily large $X$ with some $t\le KX$ such that $\varepsilon$ is $t$-periodic on $J_X$. Put
$s=\lfloor(1-\theta)X\rfloor$. The integers in $(s,\lfloor X\rfloor]$ lie in $J_X$, so $L_A(s,t)\ge\lfloor X\rfloor-s
\ge\theta X-1$, while $s+t\le(1-\theta+K)X$. Hence $L_A(s,t)/(s+t)\ge\theta/(1-\theta+K)-1/X$, and $s+t\ge s\to\infty$
as $X\to\infty$.

(2) There are infinitely many pairs $(s,t)$, with $s+t\to\infty$, such that $L_A(s,t)\ge\lambda'(s+t)$. For each put
$L^*=\lceil\lambda'(s+t)\rceil\le L_A(s,t)$ and $X=s+L^*$. Then $\varepsilon$ is $t$-periodic on $(s,X]$. From
$X\le(s+t)+L^*\le L^*/\lambda'+L^*$ we get $L^*\ge\theta X$, so $J_X\subseteq(s,X]$; also $t\le s+t\le
L^*/\lambda'\le KX$. Finally $X\ge L^*\to\infty$.

(3) Recall the definition \cite[\S2]{AB07}. For a finite word $V$ and a real $w>0$, $V^w$ is $V^{\lfloor w\rfloor}$
followed by the prefix of $V$ of length $\lceil(w-\lfloor w\rfloor)|V|\rceil$. Then $\Dio(\varepsilon)$ is the supremum
of the $\rho\ge1$ for which there are finite words $U_n,V_n$ and reals $w_n>0$ such that $U_nV_n^{w_n}$ is a prefix
of $\varepsilon$, $|U_nV_n^{w_n}|/|U_nV_n|\ge\rho$, and $(|V_n^{w_n}|)_n$ is strictly increasing. Given $s\ge0$, $t\ge1$ and an
integer $L'\ge0$, there is a prefix $UV^w$ with $|U|=s$, $|V|=t$ and $|V^w|=t+L'$ if and only if $L'\le L_A(s,t)$:
take $U=\varepsilon_1\cdots\varepsilon_s$, $V=\varepsilon_{s+1}\cdots\varepsilon_{s+t}$, $w=(t+L')/t$; the prefix
condition says $\varepsilon_{n+t}=\varepsilon_n$ for $s<n\le s+L'$. Its ratio is $1+L'/(s+t)$.

If $\lambda_A>\lambda'>0$, the pairs in (2) with $L'=\lceil\lambda'(s+t)\rceil$ give prefixes of ratio
$\ge1+\lambda'$ with $|V^w|=t+L'\to\infty$, so a subsequence satisfies all three conditions and
$\Dio(\varepsilon)\ge1+\lambda'$. Since always $\Dio\ge1$, we get $\Dio(\varepsilon)\ge1+\lambda_A$. Conversely, let
$\Dio(\varepsilon)>\rho>1$, with words $U_n,V_n$ as above, and put $s_n=|U_n|$, $t_n=|V_n|$,
$L'_n=|V_n^{w_n}|-t_n$. Then $L'_n\le L_A(s_n,t_n)$ and $L'_n\ge(\rho-1)(s_n+t_n)$. Since
$|V_n^{w_n}|=t_n+L'_n\to\infty$ and $t_n\le L'_n/(\rho-1)$, we get $L'_n\to\infty$. If one pair
$(s,t)$ occurs infinitely often, then $L_A(s,t)=\infty$, $\varepsilon$ is eventually periodic and $\lambda_A=\infty$.
Otherwise $s_n+t_n\to\infty$ along a subsequence, and $\lambda_A\ge\rho-1$. So $\Dio(\varepsilon)\le1+\lambda_A$.

The last assertion follows from (1)--(3).
\end{proof}

The following lemma replaces the lower bound of Lemma~\ref{lem:A} in base~$2$ when $A$ may contain long runs of
consecutive integers.

\begin{lemma}[base $2$, any $A$]\label{lem:A2}
Let $b=2$, $A\subseteq\ZZ_{\ge1}$, $s\ge0$, $t\ge1$, $q=2^s(2^t-1)$, and let $M\ge1$ be an integer with
$\nrm{q\xi_A}<2^{-M}$. Put $L=L_A(s,t)$. If $L<M$, let $k=L+1$. Then $A$ contains one of the four sets
\[
(s+k,\,s+M],\qquad(s+t+k,\,s+t+M],\qquad(s,\,s+M],\qquad(s+t,\,s+t+M].
\]
So either $L\ge M$, or $A$ contains a run of at least $M-L-1$ consecutive integers starting after a position $u\le
s+t+k$.
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{lem:A}, $q\xi_A\equiv F\pmod1$ with $F=\sum_{j\ge1}\delta_{s+j}2^{-j}\in[-1,1]$, so
$\nrm{q\xi_A}=\nrm F$. Assume $L<M$; then $k\le M$ and $k$ is the first index with $\delta_{s+k}\ne0$.

\emph{Case $\delta_{s+k}=+1$.} Let $J\in(k,\infty]$ be the least index $J>k$ with $\delta_{s+J}\ne-1$. For $k<j<J$
we have $\delta_{s+j}=-1$, which means $\varepsilon_{s+j}=1$. If $J>M$, then $(s+k,s+M]\subseteq A$ and we are done;
this includes $J=\infty$, in which case $A$ contains every integer larger than $s+k$. So let $J\le M$. Since
$\delta_{s+J}\in\{0,1\}$,
\[
F=2^{-k}-\sum_{k<j<J}2^{-j}+\delta_{s+J}2^{-J}+\sum_{j>J}\delta_{s+j}2^{-j}\ge2^{-(J-1)}+0-2^{-J}=2^{-J},
\]
exactly as in the proof of Lemma~\ref{lem:A}; this step does not use the hypothesis made there.
\begin{itemize}
\item If $k\ge2$, then $0<2^{-J}\le F\le\sum_{j\ge k}2^{-j}\le\frac12$, so $\nrm F=F\ge2^{-J}\ge2^{-M}$, a
contradiction.
\item If $k=1$, then $0<F\le1$ and $\nrm F=\min(F,1-F)$. If $F\le\frac12$, then $\nrm F=F\ge2^{-M}$, a
contradiction. If $F>\frac12$, let $J'\in[2,\infty]$ be the least index with $\delta_{s+J'}\ne+1$. For $j<J'$ we
have $\delta_{s+j}=+1$, which means $\varepsilon_{s+t+j}=1$. If $J'\le M$, then
$1-F=\sum_{j\ge1}(1-\delta_{s+j})2^{-j}\ge(1-\delta_{s+J'})2^{-J'}\ge2^{-J'}\ge2^{-M}$, so $\nrm F\ge2^{-M}$, a
contradiction. Hence $J'>M$ and $(s+t,s+t+M]\subseteq A$.
\end{itemize}

\emph{Case $\delta_{s+k}=-1$.} Here $\nrm F=\nrm{-F}$ and $-F=\sum_{j\ge1}\delta'_{s+j}2^{-j}$ with
$\delta'_n=\varepsilon_n-\varepsilon_{n+t}$; this is the first case with the roles of $\varepsilon_n$ and
$\varepsilon_{n+t}$ exchanged. Now $\delta'_{s+j}=-1$ means $\varepsilon_{s+t+j}=1$, and $\delta'_{s+j}=+1$ means
$\varepsilon_{s+j}=1$. The same argument gives $(s+t+k,s+t+M]\subseteq A$, or $k=1$ and $(s,s+M]\subseteq A$.

The four sets have lengths $M-k$, $M-k$, $M$, $M$ and start after $s+k$, $s+t+k$, $s$, $s+t$, all at most $s+t+k$.
\end{proof}

An exact check of Lemma~\ref{lem:A2} for $s,t<120$ (\texttt{anc/lemmaA2\_check.py}, log
\texttt{anc/lemmaA2\_check.log}) found no violation [Numerical]. For $A=\{n:\lfloor\sqrt n\rfloor\text{ even}\}$,
where $A$ and its complement both contain long runs, there are $4761$ pairs with $L<M$, and $M-L$ reaches $21$, so the
lower bound of Lemma~\ref{lem:A} really fails without its hypothesis. The squarefree numbers and the sums of two
squares give $207$ and $351$ such pairs.

\begin{proposition}\label{prop:A2P}
Let $b=2$, $A\subseteq\ZZ_{\ge1}$ and $0<\eta\le1$, and suppose that $\nrm{q(s,t)\xi_A}<q(s,t)^{-\eta}$ for
infinitely many pairs $(s,t)$. Then property P fails for
\[
\theta'=\frac{\eta}{3(1+2\eta)}\qquad\text{and}\qquad K=\frac3\eta.
\]
\end{proposition}

\begin{proof}
Only finitely many pairs have $s+t\le C$, so $s+t\to\infty$ along the given pairs. For such a pair put
$M=\lfloor\eta(s+t-1)\rfloor$. Since $q\ge2^{s+t-1}$, we have $\nrm{q\xi_A}<2^{-\eta(s+t-1)}\le2^{-M}$, and
\begin{equation}\label{eq:Mbounds}
\eta(s+t)-2<M\le\eta(s+t),\qquad\text{so}\qquad s+t<\frac{M+2}\eta .
\end{equation}
Assume $s+t$ is so large that $M\ge13$. Let $L=L_A(s,t)$. We produce a $t'$-periodic window $J_{X}(\theta')$ with
$t'\le KX$ and $X\ge(M-3)/2$; as $M\to\infty$ along the pairs, P fails for $(\theta',K)$.

\emph{Case $L\ge M/2$.} Let $L^*=\lceil M/2\rceil\le L$ and $X=s+L^*$, so $\varepsilon$ is $t$-periodic on $(s,X]$
and $L^*\ge7$. By~\eqref{eq:Mbounds}, $s<(M+2)/\eta\le(2L^*+2)/\eta$, so
\[
X\le L^*+\frac{2L^*+2}{\eta}\le L^*\Bigl(1+\frac3\eta\Bigr)=\frac{3+\eta}{\eta}L^*,\qquad
\theta'X\le\frac{3+\eta}{3+6\eta}L^*\le L^*.
\]
Hence $s=X-L^*\le(1-\theta')X$ and $J_X(\theta')\subseteq(s,X]$. Also $t<(M+2)/\eta\le(2L^*+2)/\eta\le3L^*/\eta\le
KX$.

\emph{Case $L<M/2$.} Then $k=L+1\le(M+1)/2$, and Lemma~\ref{lem:A2} gives a run $(u,u+R']\subseteq A$ with $u\le
s+t+k\le s+t+(M+1)/2$ and $R'\ge M-k\ge(M-1)/2$. Let $R=\lceil(M-1)/2\rceil\le R'$, so $R\le(M+1)/2$, and put
$X=u+R-1$ and $t'=1$. On $(u,X]$ we have $\varepsilon_n=\varepsilon_{n+1}=1$, so $\varepsilon$ is $1$-periodic there.
Further $X\le s+t+M<(M+2)/\eta+M$ and $X-u=R-1\ge(M-3)/2$. The inclusion $J_X(\theta')\subseteq(u,X]$ holds if
$\theta'X\le(M-3)/2$, which follows from
\[
\frac{\eta}{3(1+2\eta)}\cdot\frac{(1+\eta)M+2}{\eta}\le\frac{M-3}{2}
\iff M(1+4\eta)\ge13+18\eta,
\]
and this holds since $M\ge13$. Trivially $t'=1\le KX$.
\end{proof}

Our $\theta'$ is not optimal; the argument gives any $\theta'<\eta/(2+2\eta)$ for large $M$. A second exact test
(\texttt{anc/wc\_a2.py}, log \texttt{anc/wc\_a2.log}; $2400$ binary digits, $s,t<150$) runs eight sets, including
sets with planted carries where $M-L$ reaches $100$. For each case with $\nrm{q\xi_A}<q^{-\eta}$,
$\eta\in\{\frac1{20},\frac1{10},\frac15,\frac13,\frac12,\frac34,1\}$ and $M\ge13$, it rebuilds the window of the
proof above and checks it exactly. It found no violation of Lemma~\ref{lem:A2} or of
Proposition~\ref{prop:A2P} [Numerical].

\begin{theorem}\label{thm:G}
Let $A\subseteq\ZZ_{\ge1}$ and $b\ge2$. The following are equivalent:
\begin{enumerate}
\item[(a)] $\xi_A$ is irrational and $v_b'(\xi_A)=0$;
\item[(b)] $V_b(\xi_A)=1$;
\item[(c)] $\Dio(\varepsilon(A))=1$, in the sense of Adamczewski and Bugeaud \cite{AB07};
\item[(d)] $\lambda_A=0$;
\item[(e)] $A$ has property P.
\end{enumerate}
Moreover:
\begin{enumerate}
\item[(i)] $V_b(\xi_A)\ge1+\lambda_A$ for every $b\ge2$. In particular, if P fails for $(\theta,K)$, then
$V_b(\xi_A)\ge1+\theta/(1+K)>1$.
\item[(ii)] If $b\ge3$, then $V_b(\xi_A)=1+\lambda_A=\Dio(\varepsilon(A))$ for every $A$; all three are infinite
when $\varepsilon(A)$ is eventually periodic.
\item[(iii)] Whether $V_b(\xi_A)=1$ does not depend on $b$. Moreover $V_b(\xi_{\ZZ_{\ge1}\setminus A})=V_b(\xi_A)$ and
$L_{\ZZ_{\ge1}\setminus A}=L_A$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a)$\iff$(b): $V_b(\xi)=1+v_b'(\xi)$ for irrational $\xi$ (Section~1), and $V_b(\xi)=\infty$ for rational $\xi$.
(c)$\iff$(d)$\iff$(e) is Lemma~\ref{lem:Pcomb}.

(i) If $\varepsilon$ is eventually periodic, then $V_b(\xi_A)=\infty$. Otherwise, the first paragraph of the proof of
Proposition~\ref{prop:principle} applies: it uses only the upper bound $\nrm{q\xi_A}\le b^{-L}/(b-1)$ of
Lemma~\ref{lem:A}, whose proof does not use the hypothesis on $A$. It gives $V_b(\xi_A)\ge1+\lambda_A$. The second
statement follows with Lemma~\ref{lem:Pcomb}(1).

(ii) Proposition~\ref{prop:principle} makes no assumption on $A$ when $b\ge3$ beyond $\varepsilon$ not being eventually
periodic, and Lemma~\ref{lem:Pcomb}(3) identifies $1+\lambda_A$ with $\Dio$.

(b)$\Rightarrow$(d) follows from (i). For (d)$\Rightarrow$(b), let $\lambda_A=0$. Then $\varepsilon$ is not eventually
periodic, so $\xi_A$ is irrational. For $b\ge3$ use (ii). For $b=2$, suppose $V_2(\xi_A)>1$ and choose
$0<\eta\le1$ with $V_2(\xi_A)>1+\eta$. There are infinitely many triples with $|q\xi_A-a|<q^{-\eta}$, and each pair
$(s,t)$ carries at most two values of $a$, so $\nrm{q\xi_A}<q^{-\eta}$ for infinitely many pairs. By
Proposition~\ref{prop:A2P} property P fails, and by Lemma~\ref{lem:Pcomb}(1) $\lambda_A>0$, a contradiction.

(iii) Conditions (c)--(e) do not involve $b$. For $A^c=\ZZ_{\ge1}\setminus A$ we have $\delta_n(A^c)=-\delta_n(A)$, so
$L_{A^c}=L_A$. Also $\xi_{A^c}=1/(b-1)-\xi_A$ and $1/(b-1)=c/q(s,t)$ with the integer
$c=b^s(b^t-1)/(b-1)$, so $(a,s,t)\mapsto(c-a,s,t)$ matches the approximations to $\xi_A$ and to $\xi_{A^c}$ with
equal errors.
\end{proof}

\begin{remark}[what is new]\label{rem:Gnew}
The equivalences (c)$\iff$(d)$\iff$(e) are combinatorial, so Theorem~\ref{thm:G} says $V_b(\xi_A)=1\iff
\Dio(\varepsilon(A))=1$, and property P is a reformulation of $\Dio=1$ that is convenient to check. For $b\ge3$
this is Proposition~\ref{prop:principle}; the close relation between $v_b'$ and $\Dio$ is noted in \cite[\S1]{AB10},
and we claim no novelty for it. The new part is base~$2$ without the hypothesis of Proposition~\ref{prop:principle}.
There we prove only $V_2(\xi_A)=1\iff\lambda_A=0$, not $V_2(\xi_A)=1+\lambda_A$: a carry can make $\nrm{q\xi_A}$ much
smaller than $2^{-L_A(s,t)}$, and Lemma~\ref{lem:A2} then explains the approximation by a run of consecutive elements
of $A$ instead of the window at $(s,t)$.
\end{remark}

\begin{remark}[Nguyen's exponent]\label{rem:Nguyen}
Nguyen \cite[Definition~2.1 and Remark~2.2]{Ngu26} works with a variant $\Dio_{\mathrm N}$ of $\Dio$ in which the
period length tends to infinity. His words are indexed from $0$, so $a_{m-1}=\varepsilon_m$, and $\Dio_{\mathrm N}$ is
the supremum of the $\rho$ admitting integers $-1\le r_n<s_n^{\mathrm N}<t_n^{\mathrm N}$ with
$a[r_n+1,r_n+t_n^{\mathrm N}-s_n^{\mathrm N}]=a[s_n^{\mathrm N}+1,t_n^{\mathrm N}]$, $t_n^{\mathrm N}\ge\rho
s_n^{\mathrm N}$ and $s_n^{\mathrm N}-r_n\to\infty$. Put $s=r_n+1$, $t=s_n^{\mathrm N}-r_n$ and
$L'=t_n^{\mathrm N}-s_n^{\mathrm N}$. The word condition says $\varepsilon_m=\varepsilon_{m+t}$ for $s<m\le s+L'$, that
is, $L'\le L_A(s,t)$; the condition $t^{\mathrm N}_n\ge\rho s^{\mathrm N}_n$ reads $s+t+L'-1\ge\rho(s+t-1)$; and the
last condition says $t\to\infty$. Conversely $(s,t,L')$ gives $(r_n,s_n^{\mathrm N},t_n^{\mathrm N})=(s-1,s+t-1,s+t+L'-1)$.
Since $s+t\to\infty$ in both directions, the two ratios $(s+t+L')/(s+t)$ and $(s+t+L'-1)/(s+t-1)$ differ by $o(1)$.

So $\Dio_{\mathrm N}\le\Dio$: Nguyen's data give admissible data in the sense of \cite{AB07} after passing to a
subsequence with $t+L'$ strictly increasing. Conversely $\Dio_{\mathrm N}\ge\Dio$. Take data of ratio
$(s_n+t_n+L'_n)/(s_n+t_n)\ge\rho>1$ as in the proof of Lemma~\ref{lem:Pcomb}(3), with $L'_n\to\infty$. If $t_n$ is
unbounded, a subsequence with $t_n\to\infty$ is admissible for $\Dio_{\mathrm N}$. Otherwise pass to a subsequence
with $t_n=t$ fixed. If $\varepsilon$ is $t$-periodic on $(s,s+L']$, it is $kt$-periodic on $(s,s+L'-(k-1)t]$. Take
$k_n=\lfloor\sqrt{L'_n}\rfloor$, so the period $k_nt$ tends to infinity, and keep $N_n=s_n+t+L'_n$ fixed: the new
window has length $L'_n-(k_n-1)t\ge0$ for large $n$. Its ratio is $N_n/(s_n+k_nt)$, and
\[
\frac{s_n+k_nt}{N_n}=\frac{s_n+t}{N_n}+\frac{(k_n-1)t}{N_n}\le\frac1\rho+\frac{t\sqrt{L'_n}}{L'_n}\to\frac1\rho,
\]
since $N_n\ge L'_n$. So the new ratios tend to at least $\rho$. What is used is $k_nt=o(N_n)$; no comparison with $s_n$
is needed, and $s_n$ may stay bounded. Hence, for every $\rho'<\rho$, $\Dio_{\mathrm N}\ge\rho'$, and
$\Dio_{\mathrm N}=\Dio$. Nguyen's results on his exponent therefore apply to $\Dio$; this includes the genericity
result quoted in Section~1, which concerns his refined exponent and passes to $\Dio_{\mathrm N}$ by the remark after
\cite[Definition~2.5]{Ngu26}. In particular
$\Dio(\varepsilon(A))=1$, and so each corollary below, gives $\Dio_{\mathrm N}=1$. By the remark after
\cite[Definition~2.5]{Ngu26} (an unrefereed preprint), the refined exponent of $\varepsilon(A)$ then also equals~$1$.
\end{remark}

\subsection{Corollaries}
Two mechanisms verify property~P. Suppose $\varepsilon$ is $t$-periodic on $J=J_X$ with $t\le KX$.
\begin{itemize}
\item \emph{Local obstruction}, as for the primes: find a modulus $m$ of size $(\log X)^{O(1)}$ and a class $r$ modulo
$m$ such that $n\in A$, $n\equiv r\pmod m$ forces $n+t\notin A$, and show that $A$ meets this class inside $J$.
\item \emph{Rigid gaps}, as for the squares: periodicity gives $A\cap(J+t)=(A\cap J)+t$, so a fixed shift of indices
moves the elements of $A$ in $J$ by exactly $t$; convexity forbids this.
\end{itemize}

\begin{corollary}\label{cor:pc}
Let $c>1$ be real and $A_c=\{\lfloor i^c\rfloor:i\ge1\}$. Then $A_c$ has property P, with the threshold
\[
X_0(\theta,K)=\max\Bigl(\Bigl(\frac{8c}{\theta}\Bigr)^c,\ \Bigl(\frac2\kappa\Bigr)^{c/(c-1)}\Bigr),
\]
where
\[
\kappa=\frac{(c-1)\theta}{4}\cdot\begin{cases}(1-\theta)^{(c-2)/c},&c\ge2,\\(2+K)^{(c-2)/c},&1<c<2.\end{cases}
\]
Hence $V_b(\xi_{A_c})=1$, that is, $\xi_{A_c}$ is irrational and $v_b'(\xi_{A_c})=0$, for every $b\ge2$.
\end{corollary}

\begin{proof}
Write $a_i=\lfloor i^c\rfloor$. Since $(i+1)^c-i^c\ge ci^{c-1}\ge c>1$, the $a_i$ are strictly increasing. Let
$X\ge X_0(\theta,K)$ and $1\le t\le KX$, and suppose $\varepsilon$ is $t$-periodic on $J=J_X$. Let $I=\{i:a_i\in J\}$,
an interval of integers with endpoints $i_0\le i_1$.

\emph{Size of $I$.} If $(1-\theta)X+1\le i^c\le X$, then $a_i\in J$. Since $X\ge(8c/\theta)^c\ge2/\theta$, we have
$(1-\theta)X+1\le(1-\theta/2)X$. By Bernoulli's inequality $(1-x)^{1/c}\le1-x/c$, the interval
$[((1-\theta/2)X)^{1/c},X^{1/c}]$ has length at least $\theta X^{1/c}/(2c)$, so
\[
i_1-i_0\ge\frac{\theta X^{1/c}}{2c}-2\ge\frac{\theta X^{1/c}}{4c}\ge2,
\]
using $X^{1/c}\ge8c/\theta$.

\emph{Rigid gaps.} For $m\in J+t$, periodicity gives $m\in A\iff m-t\in A$, so $A\cap(J+t)=\{a_i+t:i\in I\}$. The
left side consists of consecutive elements of $A$. Define $j\ge1$ by $a_{i_0+j}=a_{i_0}+t$; comparing increasing
enumerations gives $a_{i+j}=a_i+t$ for all $i\in I$, and in particular $a_{i_1+j}-a_{i_1}=a_{i_0+j}-a_{i_0}$.

\emph{Convexity.} Let $g(y)=(y+j)^c-y^c$. Since $|a_i-i^c|<1$, the last identity gives $g(i_1)-g(i_0)<2$. On the other
hand
\[
g'(y)=c(c-1)\int_y^{y+j}z^{c-2}\,dz\ge c(c-1)\,j\,\mu,\qquad\mu=\min_{z\in[i_0,i_1+j]}z^{c-2},
\]
so $g(i_1)-g(i_0)\ge c(c-1)j(i_1-i_0)\mu\ge\frac{(c-1)\theta}{4}X^{1/c}\mu$. Now $i_0^c\ge a_{i_0}>(1-\theta)X$, and
$a_{i_1+j}=a_{i_1}+t\le(1+K)X$ gives $(i_1+j)^c<(1+K)X+1\le(2+K)X$. If $c\ge2$, then $\mu=i_0^{c-2}\ge
((1-\theta)X)^{(c-2)/c}$; if $c<2$, then $\mu=(i_1+j)^{c-2}\ge((2+K)X)^{(c-2)/c}$. In both cases
$g(i_1)-g(i_0)\ge\kappa X^{(c-1)/c}\ge2$, a contradiction. The bound is uniform in $j\ge1$, hence in $t\le KX$.
The last assertion follows from Theorem~\ref{thm:G}.
\end{proof}

The threshold is effective but huge when $c$ is close to $1$: for $c=1.01$, $\theta=0.1$ and $K=1$ it is about
$10^{441}$. The numerics for $c=1.1$ in Table~\ref{tab:sets} say nothing about this range.

\begin{remark}[a second proof of Theorem~\ref{thm:squares}]\label{rem:squares2}
For $A=\{i^2\}$ the rigid-gap step alone suffices: $a_{i+j}-a_i=2ij+j^2$ is strictly increasing in $i$, so it cannot
be constant on $I$ once $|I|\ge2$. Since $1-\sqrt{1-\theta}\ge\theta/2$, the interval $J_X$ contains two squares when
$X\ge16/\theta^2$. So the squares have property P with $X_0=16/\theta^2$, independently of $K$, and
Theorem~\ref{thm:G} gives Theorem~\ref{thm:squares} without the divisor bound. The same works for $\{i^k\}$, $k\ge2$.
\end{remark}

\begin{corollary}\label{cor:kfree}
Let $k\ge2$ and let $Q_k$ be the set of $k$-free positive integers. Then $Q_k$ has property P with an effective
threshold, and $V_b(\xi_{Q_k})=1$ for every $b\ge2$.
\end{corollary}

\begin{proof}
Let $1\le t\le KX$, suppose $\varepsilon$ is $t$-periodic on $J=J_X$, let $\ell=\ell(t)$ be the least prime not
dividing $t$, and let $r\equiv-t\pmod{\ell^k}$. If $n\in J\cap Q_k$ and $n\equiv r\pmod{\ell^k}$, then $\ell^k\mid
n+t$, so $\varepsilon_n=1\ne0=\varepsilon_{n+t}$, a contradiction. It remains to find such an $n$. As $\ell\nmid r$,
every $n\equiv r\pmod{\ell^k}$ is prime to $\ell$, so $\mathbf 1_{Q_k}(n)=\sum_{d^k\mid n,\ \ell\nmid d}\mu(d)$. For
$\ell\nmid d$ the conditions $n\equiv r\pmod{\ell^k}$ and $d^k\mid n$ define one class modulo $\ell^kd^k$, which has
$\theta X/(\ell^kd^k)+e_d$ elements in $J$, $|e_d|\le1$. Only $d\le D=X^{1/k}$ occur. Hence the number $N$ of
admissible $n$ satisfies
\[
N\ge\frac{\theta X}{\ell^k}\Bigl(\prod_{p\ne\ell}(1-p^{-k})-\sum_{d>D}d^{-k}\Bigr)-D
\ge\frac{6}{\pi^2}\cdot\frac{\theta X}{\ell^k}-3X^{1/k},
\]
using $\prod_{p\ne\ell}(1-p^{-k})\ge1/\zeta(2)=6/\pi^2$ and $\sum_{d>D}d^{-k}\le D^{2-k}/\lfloor D\rfloor\le2D^{1-k}$.
By Lemma~\ref{lem:ell}, $\ell\le C(1+\log(KX))$ with an effective absolute $C$, so $N>0$ for $X\ge X_0(\theta,K,k)$,
effectively.
\end{proof}

\begin{corollary}\label{cor:Bfree}
Let $\mathcal B=\{m_1<m_2<\cdots\}\subseteq\ZZ_{\ge2}$ be infinite and pairwise coprime with $\sum_i1/m_i<\infty$, and
let $F_{\mathcal B}=\{n\ge1:m\nmid n\text{ for all }m\in\mathcal B\}$. Put $P_k=m_1\cdots m_k$, let
$\beta(x)=m_{k(x)}$, where $k(x)$ is the least $k$ with $P_k>x$, and let $\mathcal B(x)=\#(\mathcal B\cap[1,x])$.
\begin{enumerate}
\item If
\[
\beta(x)\,\mathcal B(x)=o(x)\qquad(x\to\infty),\tag{H}
\]
then $F_{\mathcal B}$ has property P, and $V_b(\xi_{F_{\mathcal B}})=1$ for every $b\ge2$.
\item For every $b\ge2$, $V_b(\xi_{F_{\mathcal B}})\ge\limsup_{k\to\infty}m_{k+1}/P_k$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Let $1\le t\le KX$ and suppose $\varepsilon$ is $t$-periodic on $J=J_X$. Let $m^*$ be the least element of
$\mathcal B$ not dividing $t$. If $m_1,\dots,m_k$ all divide $t$, then $P_k\mid t$ by pairwise coprimality, so
$P_k\le KX$; hence $m^*\le\beta(KX)$. Let $r\equiv-t\pmod{m^*}$, so $m^*\nmid r$. If $n\in J\cap F_{\mathcal B}$ and
$n\equiv r\pmod{m^*}$, then $m^*\mid n+t$ and $\varepsilon_n\ne\varepsilon_{n+t}$, a contradiction. We count such
$n$. Let $d_0=\prod_{m\in\mathcal B}(1-1/m)>0$, fix $z=z(\mathcal B)$ with $\sum_{m>z}1/m\le d_0/2$, and let
$\mathcal B_z=\{m\in\mathcal B:m\le z,\ m\ne m^*\}$. By inclusion--exclusion over subsets of $\mathcal B_z$ and the
Chinese remainder theorem, the number of $n\in J$ with $n\equiv r\pmod{m^*}$ and $m\nmid n$ for $m\in\mathcal B_z$
is at least $(\theta X/m^*)\prod_{m\in\mathcal B_z}(1-1/m)-2^{\mathcal B(z)}\ge d_0\theta X/m^*-2^{\mathcal B(z)}$.
The elements of $\mathcal B$ larger than $z$ and at most $X$, other than $m^*$, remove at most
$\sum(\theta X/(m^*m)+1)\le d_0\theta X/(2m^*)+\mathcal B(X)$ of these, and $m^*$ divides none of them. So at least
\[
\frac{d_0\theta X}{2\beta(KX)}-2^{\mathcal B(z)}-\mathcal B(X)
\]
admissible $n$ remain. By (H) at $KX$, $\beta(KX)\mathcal B(KX)=o(X)$; since $\mathcal B(KX)\ge1$ for large $X$, also
$\beta(KX)=o(X)$, and $\mathcal B(X)\le\mathcal B(KX)$. So the count is positive for large $X$.

(2) For $1\le n\le m_{k+1}-P_k-1$, the numbers $n$ and $n+P_k$ are smaller than $m_{k+1}$, so neither is divisible by
$m_i$ with $i>k$, while $m_i\mid n\iff m_i\mid n+P_k$ for $i\le k$. Hence $L(0,P_k)\ge m_{k+1}-P_k-1$, and as
$P_k\to\infty$, $\lambda_{F_{\mathcal B}}\ge\limsup m_{k+1}/P_k-1$. Apply Theorem~\ref{thm:G}(i).
\end{proof}

For $\mathcal B=\{p^k\}$ one has $\beta(x)\asymp(\log x)^k$ and $\mathcal B(x)\asymp x^{1/k}/\log x$, so (H) holds;
Corollary~\ref{cor:kfree} is the effective special case. Condition (H) fails whenever $\limsup m_{k+1}/P_k>0$ (take
$x=P_k$, where $\beta(x)=m_{k+1}$), so (1) and (2) leave a gap: we do not know whether $V_b(\xi_{F_{\mathcal B}})=1$
when (H) fails but $\limsup m_{k+1}/P_k\le1$.

\begin{corollary}\label{cor:s2sq}
Let $\mathcal S$ be the set of positive integers that are sums of two squares. Then $\mathcal S$ has property P, and
$V_b(\xi_{\mathcal S})=1$ for every $b\ge2$.
\end{corollary}

\begin{proof}
Recall that $n\in\mathcal S$ if and only if every prime $p\equiv3\pmod4$ divides $n$ to an even power
\cite[Ch.~XX]{HW08}. Let $1\le t\le KX$, suppose $\varepsilon$ is $t$-periodic on $J=J_X$, and let $\ell$ be the least
prime $\equiv3\pmod4$ not dividing $t$. All primes $p\equiv3\pmod 4$ below $\ell$ divide $t$, so
$\theta(\ell-1;4,3)\le\log t$, where $\theta(x;4,3)=\sum_{p\le x,\ p\equiv3\,(4)}\log p$. By the prime number theorem
for arithmetic progressions \cite[Ch.~20]{Dav00}, applied to the single modulus $4$, $\theta(x;4,3)\ge x/3$ for large
$x$. Explicitly, $\theta(x;4,3)>x/2-0.40\,x/\log x>x/3$ for $x\ge10^3$ \cite[Corollary~1.7]{BMOR18}, and a direct
computation (\texttt{anc/ell3mod4\_check.py}) gives $\theta(\ell-1;4,3)\ge(\ell-1)/3$ for every prime
$\ell\equiv3\pmod4$ with $23\le\ell\le10^7$, the last failure being $\ell=19$ [Numerical]. Hence
\[
\ell\le\max(19,\,1+3\log t)\le C'(1+\log t).
\]
Put $r=\ell-t$, so $\ell\nmid r$. If $n\in J\cap\mathcal S$ and
$n\equiv r\pmod{\ell^2}$, then $n+t\equiv\ell\pmod{\ell^2}$, so $\ell$ divides $n+t$ exactly once and $n+t\notin
\mathcal S$, a contradiction.

To find such an $n$, note that the sets $\{x^2\}$ and $\{r-y^2\}$ modulo $\ell$ have $(\ell+1)/2$ elements each, so
$x_1^2+y_1^2\equiv r\pmod\ell$ for some $x_1,y_1$, not both divisible by $\ell$; say $\ell\nmid x_1$. As $\ell\nmid
2x_1$, Hensel's lemma gives $x_0\equiv x_1\pmod\ell$ with $x_0^2+y_1^2\equiv r\pmod{\ell^2}$. Put $y_0=y_1$ and
$h=\ell^2$. Every $(x,y)\in(x_0,y_0)+h\ZZ^2$ has $x^2+y^2\equiv r\pmod{\ell^2}$. Let $N(R)$ be the number of such
points with $x^2+y^2\le R^2$. Comparing areas of the squares of side $h$ centred at these points gives
$\pi(R-h/\sqrt2)^2\le h^2N(R)\le\pi(R+h/\sqrt2)^2$ for $R\ge h/\sqrt2$. With $Y=(1-\theta)X$,
\[
N(\sqrt X)-N(\sqrt Y)\ge\frac{\pi}{h^2}\Bigl(X-Y-\sqrt2\,h(\sqrt X+\sqrt Y)\Bigr)\ge\frac{\pi}{\ell^4}\bigl(\theta
X-2\sqrt2\,\ell^2\sqrt X\bigr),
\]
which is positive when $X>8\ell^4/\theta^2$. Each such point gives $n=x^2+y^2\in J\cap\mathcal S$ with $n\equiv
r\pmod{\ell^2}$. Since $\ell\le C'(1+\log(KX))$, this holds for $X\ge X_0(\theta,K)$.
\end{proof}

\begin{corollary}\label{cor:pap}
Let $m_0\ge1$ and $\gcd(r_0,m_0)=1$, and let $\mathcal P_{r_0,m_0}$ be the set of primes $p\equiv r_0\pmod{m_0}$. Then
$\mathcal P_{r_0,m_0}$ has property P, and $V_b(\xi_{\mathcal P_{r_0,m_0}})=1$ for every $b\ge2$.
\end{corollary}

\begin{proof}
Let $1\le t\le KX$, suppose $\varepsilon$ is $t$-periodic on $J=J_X$, and put $Y=(1-\theta)X$. If $m_0\nmid t$, then
for $p\in\mathcal P_{r_0,m_0}$ we have $p+t\equiv r_0+t\not\equiv r_0\pmod{m_0}$, so $p+t\notin\mathcal P_{r_0,m_0}$; and $J$
contains such a $p$ for $X\ge X_0(\theta,m_0)$ by the prime number theorem in progressions modulo $m_0$. If $m_0\mid t$, let
$\ell=\ell(t)$ be the least prime not dividing $t$; then $\ell\nmid m_0$ and $\ell\le C(1+\log(KX))$ by
Lemma~\ref{lem:ell}. Let $r_1$ be the class modulo $m_0\ell$ with $r_1\equiv r_0\pmod{m_0}$ and $r_1\equiv-t\pmod\ell$; it is
prime to $m_0\ell$. Exactly as in the proof of Theorem~\ref{thm:main}, \eqref{eq:SW} with $k=m_0\ell\le(\log X)^2$ gives
a prime $p\in J$ with $p\equiv r_1\pmod{m_0\ell}$ and $p>Y>\ell$ for $X\ge X_0(\theta,K,m_0)$. Then
$p\in\mathcal P_{r_0,m_0}$, while $\ell\mid p+t$ and $p+t>\ell$, so $p+t$ is not prime. Both cases contradict
periodicity.
\end{proof}

As for Theorem~\ref{thm:main}, the threshold in Corollary~\ref{cor:pap} is ineffective because of the
Siegel--Walfisz theorem; Remark~\ref{rem:effective} applies.

\subsection{Controls}\label{ssec:controls2}
Each of the following sets fails property~P, and each argument above fails on it at a named step.
\begin{enumerate}
\item \emph{Beatty sequences.} Let $\alpha>1$ be irrational, $a_i=\lfloor i\alpha\rfloor$ (so $a_0=0$),
$A=\{a_i:i\ge1\}$, and let $p_k/q_k$ be the convergents of $\alpha$. Since $(i+q_k)\alpha=i\alpha+p_k+(q_k\alpha-p_k)$,
\[
a_{i+q_k}-a_i=p_k+\bigl\lfloor\{i\alpha\}+q_k\alpha-p_k\bigr\rfloor.
\]
The best-approximation property $\nrm{m\alpha}\ge\nrm{q_k\alpha}$ for $0<m<q_{k+1}$ \cite[Ch.~X]{HW08} shows that the
floor vanishes, that is $a_{i+q_k}-a_i=p_k$, for all but $O(1)$ indices $0\le i<q_{k+1}$ [Proof sketch]. So the gap
$a_{i+j}-a_i$ with $j=q_k$ is constant on long ranges of $i$, and the proof of Corollary~\ref{cor:pc} fails at the
convexity step ($f(x)=\alpha x$ has $f''=0$). The local-obstruction mechanism fails because no congruence class is
excluded. As consecutive elements of $A$ go to consecutive elements, $\varepsilon$ is $p_k$-periodic on windows of
length $\gg q_{k+1}$ that start at distance $O(q_{k+1})$ from the origin, so P fails and $V_b(\xi_A)>1$ by
Theorem~\ref{thm:G}(i) [Proof sketch]. For $\alpha=(1+\sqrt5)/2$ an exact computation gives
$L_A(0,10946)=17709$, where $10946=F_{21}$, a ratio $1.6179$; this is consistent with $V_b(\xi_A)\ge1+\alpha$
[Numerical]. Sturmian words have $\Dio>1$ \cite[\S2]{AB07}.
\item \emph{Eventually periodic sets.} Let $A$ consist of the primes below $50$ and the $n>50$ with $\gcd(n,6)=1$.
Then $\xi_A$ is rational, $V_b(\xi_A)=\infty$, and P fails with $t=6$. The local obstruction fails as in
Remark~\ref{rem:controls}(1): for $t=6$ we get $\ell=5$, and $n\equiv-6\pmod5$ in $A$ has $n+6\in A$ although $5\mid
n+6$. The rigid-gap step fails because $a_{i+2}-a_i=6$ for all large $i$. In the computation below, each of the
$2499$ multiples of $6$ below $N/2$ gives a window that runs to the end of the data.
\item \emph{Very sparse $\mathcal B$-free sets.} Let $\mathcal B=\{4,9,109,11777,\dots\}$, where $m_{k+1}$ is the
least prime larger than $3P_k$ for $k\ge2$. Then $\limsup m_{k+1}/P_k\ge3$, so $V_b(\xi_{F_{\mathcal B}})\ge3$ by
Corollary~\ref{cor:Bfree}(2). The proof of Corollary~\ref{cor:Bfree}(1) fails at (H), and concretely at the count: for
$t=P_3=3924$ we get $m^*=11777$, and the class $-t$ modulo $11777$ first meets $\ZZ_{\ge1}$ at $7853$, beyond the
window $(0,7852]$. That window has ratio $L/(s+t)=7852/3924\approx2.001$ [Numerical].
\end{enumerate}

\subsection{Numerics}
Table~\ref{tab:sets} lists, for several thresholds $T$, the largest value of $L_A(s,t)/(s+t)$ over $s+t\ge T$,
$t<N/2$ and windows ending inside the first $N=3\cdot10^4$ digits. By Lemma~\ref{lem:A}, $1+L/(s+t)$ approximates
the exponent of the best approximation with denominator $q(s,t)$ (for $b=2$ when $A$ has no long runs). The
computation is an exact sieve (\texttt{anc/windows\_sets.py}; output in \texttt{anc/windows\_*\_30000.json}).

\begin{table}[H]
\centering
\caption{Largest $L_A(s,t)/(s+t)$ over $s+t\ge T$ [Numerical, $N=3\cdot10^4$].}\label{tab:sets}
\begin{tabular}{lrrrr}
\toprule
$A$ & $T=100$ & $10^3$ & $3\cdot10^3$ & $10^4$\\
\midrule
$\lfloor n^{1.1}\rfloor$ & $.360$ & $.094$ & $.072$ & $.035$\\
$\lfloor n^{1.5}\rfloor$ & $.368$ & $.139$ & $.078$ & $.047$\\
$n^2$ & $.382$ & $.124$ & $.072$ & $.040$\\
squarefree & $.210$ & $.044$ & $.027$ & $.008$\\
sums of two squares & $.120$ & $.036$ & $.011$ & $.005$\\
primes $\equiv1\pmod4$ & $.263$ & $.068$ & $.033$ & $.012$\\
primes $\equiv3\pmod4$ & $.380$ & $.077$ & $.026$ & $.012$\\
\midrule
Beatty, $\alpha=(1+\sqrt5)/2$ (control) & $1.618$ & $1.618$ & $1.618$ & $1.618$\\
Beatty, $\alpha=\sqrt2$ (control) & $2.414$ & $2.414$ & $2.414$ & $1.772$\\
sparse $\mathcal B$-free (control) & $2.001$ & $2.001$ & $2.001$ & $.9995$\\
\bottomrule
\end{tabular}
\end{table}

Every test set decays and every control stays away from $0$. For $\lfloor n^c\rfloor$ the best windows have small
periods ($t\le201$), as the rigid-gap argument suggests: with $j=1$ the window has length of order $X^{1/c}$. The
sieve-defined sets favour periods divisible by small primes, as the local obstruction suggests: the best periods for
the squarefree numbers ($72,180,900,2700$) are multiples of $36$, and for the primes in progressions modulo $4$ and
$T\ge100$ they are multiples of $12$.

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The
author directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}